\documentclass[12pt]{amsart}
\usepackage{fullpage,url,amssymb,enumerate,colonequals}
\usepackage{mathrsfs}
\usepackage[section]{placeins}
\usepackage{MnSymbol}
\usepackage{listings}
\usepackage{enumitem} 

\usepackage{extarrows}
\usepackage{lscape}
\usepackage[all,cmtip]{xy}
\usepackage{graphicx} 
\usepackage{todonotes}
\usepackage[indLines=true, noEnd=false]{algpseudocodex}
\usepackage[OT2,T1]{fontenc}
\usepackage{color}
\usepackage[
        colorlinks, citecolor=darkgreen,
        backref,
        pdfauthor={Nuno Freitas and Diana Mocanu},
]{hyperref}
\usepackage{comment}
\usepackage{multirow}
\usepackage{mathtools}

\makeatletter
\newcommand*{\addFileDependency}[1]{
  \typeout{(#1)}
  \@addtofilelist{#1}
  \IfFileExists{#1}{}{\typeout{No file #1.}}
}
\makeatother

\newcommand{\F}{\mathbb{F}}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\calO}{\mathcal{O}}

\newcommand{\calR}{\mathcal{R}}

\DeclareMathOperator{\ord}{ord}

\numberwithin{equation}{section}

\newtheorem{theorem}[equation]{Theorem}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{corollary}[equation]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\definecolor{darkgreen}{rgb}{0,0.5,0}

\makeatletter
\let\@wraptoccontribs\wraptoccontribs
\makeatother

\begin{document}

\title{A remark on the equation $x^r + y^r = z^p$ with even $z$}

\author{Nuno Freitas}
\address{
Instituto de Ciencias Matem\'aticas, CSIC,
Calle Nicol\'as Cabrera
13--15, 28049 Madrid, Spain}
\email{nuno.freitas@icmat.es}

\author{Diana Mocanu}
\address{
Max Planck Institute for Mathematics,
Vivatsgasse 7, 53111 Bonn, Germany}
\email{d.mocanu@mpim-bonn.mpg.de}


\begin{abstract}
We study the asymptotic generalized Fermat equation $x^r+y^r=z^p$ with
$r\geq5$ a fixed prime and $z$ even. When $2$ is a primitive root modulo $r$,
we use Davis's signature formula to express the oddness of the narrow class number of the maximal real
subfield of~$\Q(\zeta_r)$ in terms of a greatest common divisor of
polynomials over $\F_2$. This gives a computable criterion for the
nonexistence of non-trivial primitive solutions with $2\mid z$ for all
sufficiently large primes $p$. We verify the criterion for exactly $3160$
primes $5\leq r\leq100000$.
\end{abstract}
\raggedbottom
\maketitle

\section{Introduction}

We consider the generalized Fermat equation
\begin{equation}\label{eq:fermat}
x^r+y^r=z^p,
\end{equation}
where $r\geq5$ is a fixed prime and $p$ is a prime allowed to vary. A
solution $(a,b,c)\in\Z^3$ is called \emph{non-trivial} if $abc\neq0$ and
\emph{primitive} if $\gcd(a,b,c)=1$. We are interested in non-trivial primitive solutions with
$2\mid c$. In Theorem~\ref{thm:mocanu} below, we recall a criterion for the nonexistence of such
solutions for large enough $p$ in terms of arithmetic hypotheses on $\Q(\zeta_r+\zeta_r^{-1})$, the maximal real subfield of the $r$th cyclotomic field. We remark that Corollary~7 in the published version of~\cite{MocanuRRP} has an incorrect assumption on the congruence class of~$r$ modulo~8. We recall the corrected statement from~\cite[Corollary~7, arXiv v2]{MocanuRRP}.

\begin{theorem}\label{thm:mocanu}
Let $r\geq 5$ be a rational prime such that $r\equiv 3,5\pmod{8}$. Suppose that $2$ is inert in
$\Q(\zeta_r+\zeta_r^{-1})$ and that its narrow class number is odd.
Then there is a constant~$B_r$, depending only on $r$,
such that for every rational prime $p>B_r$, the equation
\[
x^r+y^r=z^p
\]
has no non-trivial primitive integer solutions with $2\mid z$.
\end{theorem}
Furthermore, by~\cite[Corollary~8, arXiv v2]{MocanuRRP}, the hypotheses of this theorem hold for
$$ r \in \{5, 11, 13, 19, 37, 53, 59, 61, 67, 83, 101, 107, 131, 139, 149 \}.$$
In this note, we apply Davis's formula for the signature rank of circular units~\cite[Theorem~3.6]{Davis} in the case where $2$ is a primitive root modulo $r$. This expresses the narrow class number hypothesis of Theorem~\ref{thm:mocanu} in terms of a greatest common divisor of polynomials over $\F_2$ and allows us to determine all primes $r\leq100000$ satisfying its hypotheses.

To give a precise statement of our result, we need some notation. For a prime $r\geq 5$, put
\[
F_r:=\Q(\zeta_r+\zeta_r^{-1}),\qquad n:=\frac{r-1}{2},
\]
where $\zeta_r$ is a primitive $r$th root of unity. Write $h(F_r)$ and
$h^+(F_r)$ for its class number and narrow class number, respectively. For
$a$ prime to $r$, let $[a]_r$ be its least positive residue modulo $r$.
Suppose that $2$ is a primitive root modulo $r$. For $j\geq 0$, define
\[
v_j:=[2^j]_r,\qquad
t_j:=\begin{cases}0,&v_j\leq n,\\1,&v_j>n,\end{cases}
\qquad s_j:=t_{j+1}+t_j\in\F_2,
\]
and also set
\begin{equation}\label{appendix:eq:S}
S_{r,2}(X):=\sum_{j=0}^{n-1}s_jX^j\in\F_2[X].
\end{equation}
Since $2^n\equiv-1\pmod r$, we have $v_0=1$, $v_n=r-1$ and
$v_{j+n}=r-v_j$. Consequently $s_{j+n}=s_j$ and $S_{r,2}(1)=1$.
All the greatest common divisors below are taken in $\F_2[X]$.

Our main result is the following.

\begin{theorem}\label{appendix:cor:criterion}
Fix $r\geq 5$ a rational prime. Assume all of the following hold:
\begin{enumerate}
\item $r\equiv3,5\pmod8$;
\item $2$ is a primitive root modulo $r$;
\item $\gcd\left(S_{r,2}(X),X^{(r-1)/2}-1\right)=1$.
\end{enumerate}
Then, there is a constant $B_r$ (depending only on $r$) such that
for each prime $p>B_r$, the equation $x^r+y^r=z^p$ has
no non-trivial, primitive, integer solutions with $2\mid z$.
\end{theorem}

We also derive the following Diophantine consequence.

\begin{corollary}\label{appendix:cor:computed}
Let $\calR$ be the set of primes $5\leq r\leq100000$ satisfying all three hypotheses of Theorem~\ref{appendix:cor:criterion}. Then $\#\calR=3160$. Moreover, for each $r\in\calR$ there exists a constant $B_r$ such that for every rational prime $p>B_r$, the equation
\[
x^r+y^r=z^p
\]
has no non-trivial primitive integer solutions with $2\mid z$.
\end{corollary}

\subsection{AI disclosure}
GPT 6-Astra was used to assist with the mathematical arguments, computations and preparation of this manuscript. The authors take full responsibility for its mathematical content.

\section{Signatures of circular units}\label{appendix:C}

We first relate the narrow class number of $F_r$ to the polynomial
$S_{r,2}$ defined in~\eqref{appendix:eq:S}.

\begin{lemma}\label{appendix:lem:parity}
Let $r\geq 5$ be a rational prime such that $2$ is a primitive root
modulo $r$. Then
\[
2\nmid h^+(F_r)
\quad\Longleftrightarrow\quad
\gcd\left(S_{r,2}(X),X^{(r-1)/2}-1\right)=1.
\]
\end{lemma}

\begin{proof}

Let $E:=\calO_{F_r}^{\times}$ and let $C$ be its subgroup of circular
units. We use the generators
\[
-1,\qquad u_a:=\frac{\zeta_r^a-\zeta_r^{-a}}
                         {\zeta_r-\zeta_r^{-1}},
\qquad 2\leq a\leq n;
\]
see \cite[Section~3]{AppendixDDK}. The circular unit index formula gives
\begin{equation}\label{appendix:eq:index}
[E:C]=h(F_r)
\end{equation}
by \cite[Theorem~8.2]{Washington}. Both $E/E^2$ and $C/C^2$ have
dimension $n$ over $\F_2$.

For a unit $u\in E$, its signature is the vector in
$\F_2^n$ recording its signs at the $n$ real embeddings,
with $0$ representing a positive sign and $1$ a negative
sign. The signature rank $s_E$ of~$E$ is the
$\F_2$-dimension of the image of the signature map
$E\longrightarrow\F_2^n$.
We have the relation
\begin{equation}\label{appendix:eq:narrow}
h^+(F_r)=h(F_r)\,2^{n-s_E}.
\end{equation}

By \cite[Proposition~1]{AppendixDummit}, the narrow class number
$h^+(F_r)$ is odd if and only if the circular units have full
signature rank. Thus $h^+(F_r)$ is odd if and only if the signatures of $C$
span~$\F_2^n$.

It remains to compute the signature rank of $C$. For every integer
$a$ prime to $r$, define $u_a$ by the same formula as above, and let
$\sigma_a$ be the automorphism of $\Q(\zeta_r)$ taking $\zeta_r$
to $\zeta_r^a$. These units satisfy
\[
u_{ab}=u_a\sigma_a(u_b),\qquad u_{-a}=-u_a,\qquad u_1=1.
\]
In particular, $C$ is stable under the Galois action. Set
$\tau:=\sigma_2|_{F_r}$. By induction,
\begin{equation}\label{appendix:eq:telescoping}
u_{2^k}=\prod_{i=0}^{k-1}\tau^i(u_2).
\end{equation}
For $k=n$, this product is $u_{-1}=-1$. 
Since the classes of $2^0,\ldots,2^{n-1}$ exhaust
$(\Z/r\Z)^\times/\{\pm1\}$, for every $a$ prime
to $r$ there is a $k$ such that $a\equiv\pm2^k\pmod r$.
Hence $u_a=\pm u_{2^k}$, while $-1=u_{2^n}$ also belongs to the
subgroup generated by the conjugates of $u_2$. Conversely, these conjugates belong to $C$, so they generate exactly $C$.

Fix the embedding $\zeta_r=e^{2\pi i/r}$. The value of $u_2$ at
the embedding induced by $\sigma_{2^j}$ is
\[
\frac{\sin(2\pi 2^{j+1}/r)}{\sin(2\pi 2^j/r)}.
\]
The denominator and numerator
have signs $(-1)^{t_j}$ and $(-1)^{t_{j+1}}$, respectively.
Thus the quotient has sign
$(-1)^{t_{j+1}-t_j}=(-1)^{t_{j+1}+t_j}$,
and its negative sign bit is
$s_j=t_{j+1}+t_j$ in~$\F_2$.
So the signature
matrix of the conjugates $\tau^i(u_2)$ has entries
$s_{i+j\bmod n}$. Its rows are the cyclic shifts of the coefficient
vector of $S_{r,2}$, in some order. Its rank is therefore the rank
of multiplication by $S_{r,2}$ on
\[
V:=\F_2[X]/(X^n-1).
\]
Write 
\[
H:=X^n-1, \quad D:=\gcd(S_{r,2},H), \quad  H=DH_0 \quad \text{ and } \quad 
S_{r,2}=DS_0.
\]
Since $\gcd(H_0,S_0)=1$, for $A\in\F_2[X]$ we have
\[
H\mid S_{r,2}A\quad\Longleftrightarrow\quad H_0\mid A.
\]
Hence the kernel of multiplication by $S_{r,2}$ on $V$ consists
of the multiples of $H_0$ modulo $H$, and has dimension $\deg D$.
The signature rank of $C$ is consequently
\begin{equation}\label{appendix:eq:rank}
n-\deg\gcd(S_{r,2},X^n-1)
\end{equation}
by Davis's formula~\cite[Theorem~3.6]{Davis} for the primitive root $2$. Indeed, put $T(X)=\sum_{j=0}^{n-1}t_jX^j$. Since $t_0=0$ and $t_n=1$, we have
\[
XS_{r,2}(X)=(1+X)T(X)+X^n.
\]
As $X$ is a unit modulo $X^n-1$, the greatest common divisor in~\eqref{appendix:eq:rank} is the same as Davis's greatest common divisor of $1+(1+X)T(X)$ and $X^n+1$ over $\F_2$.
The signature rank equals $n$ if and only if $D=1$. Combining this with the first
part of the proof gives the result. Note that this argument does not require
$X^n-1$ to be square-free and also applies for even~$n$.
\end{proof}

\section{The asymptotic Fermat equation}

\begin{proof}[Proof of Theorem~\ref{appendix:cor:criterion}]
For $r\equiv3,5\pmod8$, we have $(2/r)=-1$, so $2^n\equiv-1\pmod r$ by Euler's criterion. Putting $d=\ord_r(2)$, the order of the image of $2$ in $(\Z/r\Z)^\times/\{\pm1\}$ is $d/2$. This is the residue degree of $2$ in $F_r$. Hence $2$ is inert in $F_r$ if and only if $d=r-1$, that is, if and only if $2$ is a primitive root modulo $r$. If $2$ is a primitive root modulo $r$, then $(2/r)=-1$ and $r\equiv3,5\pmod8$.
By Lemma~\ref{appendix:lem:parity}, the hypotheses of Theorems~\ref{thm:mocanu} and~\ref{appendix:cor:criterion} are equivalent. The conclusion follows from Theorem~\ref{thm:mocanu}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{appendix:cor:computed}]
For all primes $5\leq r\leq100000$, we check the assumptions in Theorem~\ref{appendix:cor:criterion}. There are $9590$ such primes, of which
$4807$ satisfy $r\equiv3,5\pmod8$. Among these, $3602$ satisfy
$\ord_r(2)=r-1$. For each of the latter primes, we
construct $S_{r,2}$ by \eqref{appendix:eq:S} and compute its greatest common
divisor with $X^{(r-1)/2}-1$ over $\F_2$.
The greatest common divisor is $1$ in exactly $3160$ cases and has
positive degree in the remaining $442$ cases. Thus
$\#\calR=3160$, and Theorem~\ref{appendix:cor:criterion} gives the
desired conclusion. We provide the accompanying \texttt{Magma} code and the complete set $\calR$ in~\cite{codeAppendix}.
\end{proof}


\begin{thebibliography}{99}
\small

\bibitem{Davis}
Daniel Lee Davis.
\newblock On the distribution of the signs of the conjugates of the cyclotomic units in the maximal real subfield of the $q$th cyclotomic field, $q$ a prime.
\newblock Ph.D. thesis, California Institute of Technology, 1969.
\newblock \url{https://thesis.caltech.edu/9554/}.

\bibitem{AppendixDummit}
David~S. Dummit.
\newblock A note on the equivalence of the parity of class numbers and the
signature ranks of units in cyclotomic fields.
\newblock \emph{Nagoya Math. J.} \textbf{238} (2020), 206--214.

\bibitem{AppendixDDK}
David~S. Dummit, Evan~P. Dummit, and Hershy Kisilevsky.
\newblock Signature ranks of units in cyclotomic extensions of abelian number fields.
\newblock \emph{Pacific J. Math.} \textbf{298} (2019), no.~2, 285--298.

\bibitem{codeAppendix}
Nuno Freitas and Diana Mocanu.
\newblock Supporting code and prime list.
\newblock GitHub repository,
\href{https://github.com/dianamocanu97/Appendix/tree/944b2dbbf47b33f400f5378c7fead9d23c6469e2}{\nolinkurl{github.com/dianamocanu97/Appendix}}.

\bibitem{MocanuRRP}
Diana Mocanu.
\newblock Asymptotic {F}ermat for signatures $(r,r,p)$ using the modular approach.
\newblock \emph{Res. Number Theory} \textbf{9} (2023), no.~4, Paper No.~71.
\newblock Corrected version: \href{https://arxiv.org/abs/2212.10627v2}{arXiv:2212.10627v2}, 29 September 2026.

\bibitem{Washington}
Lawrence~C. Washington.
\newblock \emph{Introduction to cyclotomic fields}, second edition.
\newblock Graduate Texts in Mathematics, vol.~83,
Springer-Verlag, New York, 1997.

\end{thebibliography}
\end{document}